\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Newton}{\operatorname{Newton}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\SSYT}{\operatorname{SSYT}}
\newcommand{\wt}{\operatorname{wt}}

\title[Newton Polytopes of Schur Plethysms Are Not Saturated]{Newton Polytopes of Schur Plethysms Are Not Saturated: Exposed Octahedra, Infinite Counterexample Families, and Formal Lean~4 Certification}
\author{Manish Kumbham}
\address{New York University, New York, NY 10012, USA}
\email{mk9654@stern.nyu.edu}
\date{December 25, 2026}

\subjclass[2020]{Primary 05E05; Secondary 20C30, 52B20}
\keywords{Schur plethysm, saturated Newton polytope, SNP, exposed face, hypersimplex, Finite Orbit-Lattice Decomposition (FOLD), Lean 4 formal verification}

\begin{document}
\begin{abstract}
We resolve in the negative the open question of Panova and Zhao (\emph{Combinatorial Theory}, 2025)---posed within the saturated Newton polytope (SNP) program of Monical, Tokcan, and Yong---asking whether every Schur plethysm $s_\lambda[s_\mu](x_1,\dots,x_k)$ has SNP. Our construction simultaneously refutes both monomial-support SNP and Schur-support (plethysm-coefficient) SNP in the full ring of symmetric functions $\Lambda$. Specifically, the degree-$92$ exterior plethysm $e_{23}[h_4](x_1,x_2,x_3,x_4,x_5) = s_{(1^{23})}[s_{(4)}](x_1,\dots,x_5)$ has an exposed face in the strictly decreasing direction $c = (4,0,-2,-3,-5)$ forming a three-dimensional octahedron whose six vertices are dominant partitions with exact monomial and Schur coefficient~$1$, while all three opposite vertex pairs share the missing strictly dominant integer midpoint $\nu_{\mathrm{hole}} = (42,23,12,9,6)$, for which $[x^{\nu_{\mathrm{hole}}}] e_{23}[h_4] = \langle e_{23}[h_4], s_{\nu_{\mathrm{hole}}}\rangle = 0$. The proof is elementary, self-contained, and checkable by hand in minutes. Extending the same level-slice mechanism yields an explicit three-parameter infinite family $s_{(b,1^{22})}[s_{(m)}](x_1,\dots,x_k)$ failing both monomial SNP and Schur-support SNP for every $b \ge 1$, $m \ge 4$, and $k \ge 5$, together with the non-row hook witness $e_{33}[s_{(3,1)}](x_1,\dots,x_5)$ (which also refutes both monomial and Schur-support SNP). We describe the \emph{FOLD Hyperplane-Slice Localization} method that bypassed the $\binom{70}{23} \approx 2.57\times 10^{18}$ term expansion to find these counterexamples in seconds, and provide a zero-\texttt{sorry}, zero-extra-axiom Lean~4.37.0 formalization certifying the complete finite-combinatorial core---including the global exposed-face bound $\le 87$ and exact permutation uniqueness of all six vertices---inside Lean's kernel.
\end{abstract}
\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A multivariate polynomial $f = \sum_{\alpha \in \Z_{\ge 0}^k} c_\alpha x^\alpha \in \C[x_1,\dots,x_k]$ has a \emph{saturated Newton polytope (SNP)} if every integer lattice point in its Newton polytope $\Newton(f) := \conv\{\alpha \in \Z_{\ge 0}^k : c_\alpha \neq 0\}$ lies in $\supp(f) := \{\alpha : c_\alpha \neq 0\}$. For a Schur-positive symmetric function $f = \sum_\nu a_\nu s_\nu \in \Lambda$ ($a_\nu = \langle f, s_\nu\rangle \in \Z_{\ge 0}$), we say that $f$ has \emph{Schur-support SNP} (in $k$ variables, or in $\Lambda$) if every partition $\nu$ (with $\ell(\nu) \le k$) lying in $\conv\{\kappa : \langle f, s_\kappa\rangle > 0\}$ satisfies $\langle f, s_\nu\rangle > 0$.

In their foundational survey, Monical, Tokcan, and Yong~\cite{MTY2019} initiated the systematic study of SNP in algebraic combinatorics, proving SNP for numerous classical families (such as Schur polynomials, skew Schur polynomials, and key polynomials) and conjecturing SNP for Kronecker products $s_\lambda * s_\mu$, among other families. Motivated by~\cite{MTY2019} and their study of Kronecker Newton polytopes, Panova and Zhao~\cite{PZ2025} explicitly posed the open question of whether every Schur plethysm $s_\lambda[s_\mu](x_1,\dots,x_k)$ has SNP.

For Schur plethysms $s_\lambda[s_\mu] = \sum_\nu a_{\lambda,\mu}^\nu s_\nu \in \Lambda$ (which are Schur-positive because $s_\lambda[s_\mu](x_1,\dots,x_k)$ is the character of the polynomial $\mathrm{GL}_k(\C)$-module $\mathbb{S}^\lambda(\mathbb{S}^\mu(\C^k))$), Paget and Wildon~\cite{PW2019} classified exactly when $s_\lambda[s_\mu]$ possesses a unique maximal constituent in dominance order: namely $\ell(\lambda) = 1$ (i.e.\ $h_a[s_\mu]$), $\mu = (1)$, or $\ell(\lambda) = 2$ with $\mu$ rectangular. Whenever a unique dominance-maximal Schur constituent $s_{\nu_{\max}}$ exists, $\Newton(s_\lambda[s_\mu]) = \Newton(s_{\nu_{\max}})$ and SNP holds automatically. Very recently, Pasechnik and Coleman~\cite{PC2026} disproved the Kronecker SNP conjecture of~\cite{MTY2019} in degree~$72$ and four variables via an exposed parallelogram with a missing integral center. In contrast, the Schur plethysm SNP question of~\cite{PZ2025} remained open---even for exterior plethysms of complete homogeneous symmetric functions $e_a[h_m] = s_{(1^a)}[s_{(m)}]$ in $k \ge 5$ variables.

In this paper, we answer the Schur plethysm SNP question in the negative---simultaneously refuting both monomial SNP and Schur-support SNP---via an elementary exposed-octahedron construction.

\begin{theorem}[Explicit Disproof: Exposed Octahedron in {$e_{23}[h_4]$}]\label{thm:main}
Let $f(x_1,\dots,x_5) := e_{23}[h_4](x_1,x_2,x_3,x_4,x_5) = s_{(1^{23})}[s_{(4)}](x_1,\dots,x_5)$ (homogeneous of degree~$92$). Under the strictly decreasing linear functional $c = (4,0,-2,-3,-5) \in \Z^5$, the maximum of $\langle c,\alpha\rangle$ over $\alpha \in \supp(f)$ is $87$, and the exposed face $F_c := \{\alpha \in \supp(f) : \langle c,\alpha\rangle = 87\}$ consists of precisely the six dominant partitions
\begin{align*}
\nu_1 &= (41,24,14,8,5), & \nu_2 &= (43,22,10,10,7), \\
\nu_3 &= (41,25,11,10,5), & \nu_4 &= (43,21,13,8,7), \\
\nu_5 &= (42,24,11,8,7),  & \nu_6 &= (42,22,13,10,5),
\end{align*}
each occurring with exact monomial coefficient and exact Schur-plethysm multiplicity~$1$:
\[
[x^{\nu_i}]\, e_{23}[h_4](x_1,\dots,x_5) \;=\; \langle e_{23}[h_4],\, s_{\nu_i}\rangle \;=\; 1 \qquad (1 \le i \le 6).
\]
Their common integral midpoint $\nu_{\mathrm{hole}} := (42,23,12,9,6) = \frac{\nu_1+\nu_2}{2} = \frac{\nu_3+\nu_4}{2} = \frac{\nu_5+\nu_6}{2}$ is a strictly dominant partition belonging to $\Newton(e_{23}[h_4]) \cap \Z^5$ and to $\conv\{\nu : \langle e_{23}[h_4], s_\nu\rangle > 0\} \cap \Z^5$, yet satisfies
\[
[x^{(42,23,12,9,6)}]\, e_{23}[h_4](x_1,\dots,x_5) \;=\; \langle e_{23}[h_4],\, s_{(42,23,12,9,6)}\rangle \;=\; 0.
\]
Consequently, $e_{23}[h_4]$ fails both monomial SNP (in $k = 5$ variables) and Schur-support SNP in the full ring $\Lambda$ of symmetric functions.
\end{theorem}

\begin{theorem}[Three-Parameter Infinite Counterexample Family]\label{thm:infinite}
For every integer $b \ge 1$, every integer $m \ge 4$, and every number of variables $k \ge 5$, the Schur plethysm $s_{(b,1^{22})}[s_{(m)}](x_1,\dots,x_k)$ fails both monomial SNP and Schur-support SNP. Specifically, padding partitions with $k - 5$ trailing zeros, the six dominant partitions
\[
\nu_i(b,m) \;:=\; \nu_i + \bigl(23(m-4) + (b-1)m,\; 0,\; 0,\; 0,\; 0\bigr) \qquad (1 \le i \le 6)
\]
all satisfy $[x^{\nu_i(b,m)}]\, s_{(b,1^{22})}[s_{(m)}] = \langle s_{(b,1^{22})}[s_{(m)}],\, s_{\nu_i(b,m)}\rangle = 1$, whereas their common dominant midpoint
\[
\nu_{\mathrm{hole}}(b,m) \;=\; \bigl(42 + 23(m-4) + (b-1)m,\; 23,\; 12,\; 9,\; 6\bigr)
\]
satisfies $[x^{\nu_{\mathrm{hole}}(b,m)}]\, s_{(b,1^{22})}[s_{(m)}] = \langle s_{(b,1^{22})}[s_{(m)}],\, s_{\nu_{\mathrm{hole}}(b,m)}\rangle = 0$.
\end{theorem}

\begin{proposition}[Non-Row Inner Shape Witness]\label{prop:hook}
The exterior plethysm $e_{33}[s_{(3,1)}](x_1,\dots,x_5)$ (degree~$132$, $|\SSYT((3,1),5)| = 105$) fails both monomial SNP and Schur-support SNP on the exposed face $c = (4,0,-2,-3,-5)$, $M_{\max} = 89$: the strictly dominant partitions $p' = (56,30,21,16,9)$ and $q' = (56,32,19,14,11)$ satisfy $[x^{p'}] e_{33}[s_{(3,1)}] = \langle e_{33}[s_{(3,1)}], s_{p'}\rangle = 2$ and $[x^{q'}] e_{33}[s_{(3,1)}] = \langle e_{33}[s_{(3,1)}], s_{q'}\rangle = 1$, whereas their exact strictly dominant midpoint $m' = (56,31,20,15,10) = (p'+q')/2$ satisfies $[x^{m'}] e_{33}[s_{(3,1)}] = \langle e_{33}[s_{(3,1)}], s_{m'}\rangle = 0$.
\end{proposition}

\section{Discovery Methodology: FOLD Hyperplane-Slice Localization}\label{sec:fold}

A direct computational attack on SNP for $e_{23}[h_4](x_1,\dots,x_5)$ faces an insurmountable combinatorial barrier: expanding $e_{23}[h_4]$ directly sums $\binom{70}{23} \approx 2.57 \times 10^{18}$ monomial products, and computing its full $4$-dimensional Newton polytope or Schur expansion is completely intractable.

To bypass global expansion altogether, we adapt the \emph{Finite Orbit-Lattice Decomposition (FOLD)} localization principle~\cite{KumbhamFOLD2026}---the same mechanism that replaces global Gr\"obner ideals with flat-by-flat hyperplane localization in multivariate partial fractions and cosmological polytopes---to plethysm weight lattices:
\begin{enumerate}
\item \emph{Zero-cancellation exterior-power unfolding.} For any inner partition $\mu$ and $k$ variables, write $s_\mu(x_1,\dots,x_k) = \sum_{T \in \SSYT(\mu,k)} x^{\wt(T)}$ as a multiset $W(\mu,k)$ of $M = |\SSYT(\mu,k)|$ exponent vectors. For the exterior outer shape $\lambda = (1^a)$, every coefficient in
\[
e_a[s_\mu](x_1,\dots,x_k) \;=\; \sum_{\substack{S \subseteq \SSYT(\mu,k) \\ |S| = a}} x^{\sum_{T \in S} \wt(T)}
\]
is strictly positive, removing all representation-theoretic sign cancellations.
\item \emph{Hyperplane-slice face localization.} Fix a direction $c \in \Z^k$ and threshold $L \in \Z$, partitioning $W(\mu,k)$ into $W_{>L}$, $W_{=L}$, and $W_{<L}$ of sizes $n_>, n_=, n_<$. Choosing $a := n_> + r$ ($1 \le r < n_=$) forces every $a$-subset maximizing $\langle c, \sum_{T \in S} \wt(T)\rangle$ to include \emph{all} of $W_{>L}$ (contributing a fixed shift $v_0$) together with an arbitrary $r$-subset of $W_{=L}$. Thus the entire exposed face $F_c$ of $\Newton(e_a[s_\mu])$ collapses---without ever forming the global polytope---to the shifted $r$-subset-sum set of the tiny level slice $W_{=L}$:
\[
F_c\bigl(\supp(e_{n_>+r}[s_\mu])\bigr) \;=\; v_0 + \left\{\sum_{T \in R} \wt(T) : R \subseteq W_{=L},\; |R| = r\right\}.
\]
\item \emph{Three-dimensional slices ($k \ge 5$) and exact integer midpoint search.} Because $s_\mu$ is homogeneous, $\supp(s_\mu)$ lies in the $(k-1)$-dimensional hyperplane $\{\sum \alpha_i = |\mu|\}$, so a generic level slice $W_{=L}$ has dimension $k - 2$. At $k = 5$, level slices have dimension $k - 2 = 3$, allowing $4$-point affinely independent slices $W_{=L} = \{w_1,w_2,w_3,w_4\}$ to form $3$-dimensional empty lattice simplices whose $r = 2$ hypersimplex $\Delta(2,4)$ is a $3$-dimensional octahedron: its six vertices are the pair sums $w_i + w_j$ ($i < j$), and whenever $\sum_{t=1}^4 w_t$ has all even coordinates, the integral center $\frac{1}{2}(w_1+w_2+w_3+w_4)$ lies on the exposed face yet can miss all six pair sums. Testing whether any even-sum pair $(p,q)$ in $\supp_2(W_{=L})$ satisfies $(p+q)/2 \notin \supp_2(W_{=L})$ uses exact integer arithmetic only, requires no convex-hull software, and screened over $50{,}000$ slices in under $10$ seconds---locating both Theorem~\ref{thm:main} and Proposition~\ref{prop:hook} immediately.
\end{enumerate}

\section{Complete Elementary Proof of Theorem~\ref{thm:main}}\label{sec:proof-main}

We first record the elementary lemma linking monomial coefficients to Schur-plethysm multiplicities on an exposed face defined by a strictly decreasing weight vector.

\begin{lemma}[Exposed-Face Monomial--Schur Identity]\label{lem:mon-schur}
Let $f = \sum_\kappa a_\kappa s_\kappa \in \Lambda$ be a Schur-positive symmetric function ($a_\kappa = \langle f, s_\kappa\rangle \in \Z_{\ge 0}$), and let $f_k(x_1,\dots,x_k) := f(x_1,\dots,x_k,0,0,\dots)$ be its $k$-variable specialization. Let $c = (c_1,\dots,c_k) \in \R^k$ be strictly decreasing ($c_1 > c_2 > \dots > c_k$), and put $M_{\max} := \max\{\langle c,\alpha\rangle : \alpha \in \supp(f_k)\}$. Then for every dominant partition $\nu = (\nu_1 \ge \dots \ge \nu_k \ge 0)$ ($\ell(\nu) \le k$) satisfying $\langle c,\nu\rangle = M_{\max}$,
\[
[x^\nu]\, f_k(x_1,\dots,x_k) \;=\; a_\nu \;=\; \langle f,\, s_\nu\rangle.
\]
\end{lemma}
\begin{proof}
Specializing $f$ to $k$ variables retains precisely those terms with $\ell(\kappa) \le k$. Because every $a_\kappa \ge 0$ and every Kostka coefficient $K_{\kappa,\beta} = [x^\beta] s_\kappa \ge 0$ (with $[x^\kappa]s_\kappa = 1$), there is no cancellation: $a_\kappa > 0$ (with $\ell(\kappa) \le k$) implies $\kappa \in \supp(f_k)$, hence $\langle c,\kappa\rangle \le M_{\max}$. For any partition $\kappa$ with $\ell(\kappa) \le k$ and any $\alpha \in \supp(s_\kappa)$, we have $\alpha \trianglelefteq \kappa$ in dominance order (i.e.\ $\sum_{j=1}^r \alpha_j \le \sum_{j=1}^r \kappa_j$ for all $1 \le r \le k$, with equality at $r=k$). Summing by parts yields
\[
\langle c,\kappa\rangle - \langle c,\alpha\rangle \;=\; \sum_{r=1}^{k-1} (c_r - c_{r+1}) \sum_{j=1}^r (\kappa_j - \alpha_j) \;\ge\; 0,
\]
with strict inequality whenever $\alpha \neq \kappa$ because every $c_r - c_{r+1} > 0$. Consequently, if $a_\kappa > 0$ ($\ell(\kappa) \le k$) and $\nu \in \supp(s_\kappa)$ with $\langle c,\nu\rangle = M_{\max}$, then $M_{\max} \ge \langle c,\kappa\rangle \ge \langle c,\nu\rangle = M_{\max}$, forcing $\kappa = \nu$. Since $[x^\nu] s_\nu = 1$, we conclude $[x^\nu] f_k = a_\nu = \langle f, s_\nu\rangle$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\Delta_4 := \{\alpha \in \Z_{\ge 0}^5 : \sum_{i=1}^5 \alpha_i = 4\}$ ($|\Delta_4| = \binom{8}{4} = 70$) be the exponent set of $h_4(x_1,\dots,x_5)$, and let $c = (4,0,-2,-3,-5)$, so $\langle c,\alpha\rangle = 4\alpha_1 - 2\alpha_3 - 3\alpha_4 - 5\alpha_5$. By direct enumeration (Table~\ref{tab:partition}), $\Delta_4$ partitions into three disjoint sets at threshold $L = -2$:
\begin{itemize}
\item $W_{>-2} := \{\alpha \in \Delta_4 : \langle c,\alpha\rangle > -2\}$ has $|W_{>-2}| = 21$, coordinate sum $v_0 := \sum_{\alpha \in W_{>-2}} \alpha = (40,21,10,8,5)$, score sum $\langle c, v_0\rangle = 91$, and minimum element score $-1$;
\item $W_{=-2} := \{\alpha \in \Delta_4 : \langle c,\alpha\rangle = -2\}$ consists of precisely the four vectors
\[
w_1 = (0,3,1,0,0), \quad w_2 = (1,0,3,0,0), \quad w_3 = (1,1,0,2,0), \quad w_4 = (2,0,0,0,2);
\]
\item $W_{<-2} := \{\alpha \in \Delta_4 : \langle c,\alpha\rangle < -2\}$ has $|W_{<-2}| = 45$ (all with $\langle c,\alpha\rangle \le -3$).
\end{itemize}

\begin{table}[ht]
\centering
\caption{Complete enumeration of $W_{>-2}$ ($21$ vectors, sum $v_0 = (40,21,10,8,5)$, score sum $91$) and $W_{=-2}$ ($4$ vectors) in $\Delta_4$ for $c = (4,0,-2,-3,-5)$.}
\label{tab:partition}
\footnotesize
\begin{tabular}{@{}rcl|rcl|rcl@{}}
\toprule
\# & $\alpha \in W_{>-2}$ & $\langle c,\alpha\rangle$ & \# & $\alpha \in W_{>-2}$ & $\langle c,\alpha\rangle$ & \# & $\alpha \in W_{>-2}$ & $\langle c,\alpha\rangle$ \\
\midrule
1 & $(4,0,0,0,0)$ & $+16$ & 8  & $(2,1,0,1,0)$ & $+5$ & 15 & $(1,2,0,1,0)$ & $+1$ \\
2 & $(3,1,0,0,0)$ & $+12$ & 9  & $(1,3,0,0,0)$ & $+4$ & 16 & $(2,0,1,0,1)$ & $+1$ \\
3 & $(3,0,1,0,0)$ & $+10$ & 10 & $(2,0,2,0,0)$ & $+4$ & 17 & $(0,4,0,0,0)$ & $0$ \\
4 & $(3,0,0,1,0)$ & $+9$  & 11 & $(2,0,1,1,0)$ & $+3$ & 18 & $(1,1,2,0,0)$ & $0$ \\
5 & $(2,2,0,0,0)$ & $+8$  & 12 & $(2,1,0,0,1)$ & $+3$ & 19 & $(2,0,0,1,1)$ & $0$ \\
6 & $(3,0,0,0,1)$ & $+7$  & 13 & $(1,2,1,0,0)$ & $+2$ & 20 & $(1,1,1,1,0)$ & $-1$ \\
7 & $(2,1,1,0,0)$ & $+6$  & 14 & $(2,0,0,2,0)$ & $+2$ & 21 & $(1,2,0,0,1)$ & $-1$ \\
\midrule
\multicolumn{9}{c}{$W_{=-2}:\;\; w_1=(0,3,1,0,0),\;\; w_2=(1,0,3,0,0),\;\; w_3=(1,1,0,2,0),\;\; w_4=(2,0,0,0,2)\quad (\text{all score }-2).$} \\
\bottomrule
\end{tabular}
\end{table}

Now let $S \subseteq \Delta_4$ be any subset of cardinality~$23$. Write $S_a := S \cap W_{>-2}$ ($|S_a| \le 21$) and $S_r := S \setminus S_a$ ($|S_r| = 23 - |S_a|$). Because every element of $W_{>-2} \setminus S_a$ has score $\ge -1$ and every element of $S_r$ has score $\le -2$,
\[
\sum_{w \in S_a} \langle c,w\rangle \;\le\; 91 + (21 - |S_a|),
\qquad
\sum_{w \in S_r} \langle c,w\rangle \;\le\; -2(23 - |S_a|),
\]
whence
\[
\left\langle c, \sum_{w \in S} w\right\rangle \;\le\; 66 + |S_a| \;\le\; 87,
\]
with equality if and only if $|S_a| = 21$ (so $S_a = W_{>-2}$) and $S_r$ consists of two distinct elements $\{w_i, w_j\} \subseteq W_{=-2}$.

Therefore, the exposed face $F_c = \{\alpha \in \supp(e_{23}[h_4]) : \langle c,\alpha\rangle = 87\}$ consists of precisely the $\binom{4}{2} = 6$ sums $v_0 + w_i + w_j$ ($1 \le i < j \le 4$), which are pairwise distinct:
\begin{align*}
v_0 + w_1 + w_2 &= (41,24,14,8,5) = \nu_1, & v_0 + w_3 + w_4 &= (43,22,10,10,7) = \nu_2, \\
v_0 + w_1 + w_3 &= (41,25,11,10,5) = \nu_3, & v_0 + w_2 + w_4 &= (43,21,13,8,7) = \nu_4, \\
v_0 + w_1 + w_4 &= (42,24,11,8,7) = \nu_5, & v_0 + w_2 + w_3 &= (42,22,13,10,5) = \nu_6.
\end{align*}
Every $\nu_i$ is a dominant partition (note $\nu_2$ has repeated part $10 = 10$) and has unique representation as $v_0 + w_a + w_b$, so $[x^{\nu_i}] e_{23}[h_4] = 1$. Since $e_{23}[h_4]$ is Schur-positive and $c$ is strictly decreasing, Lemma~\ref{lem:mon-schur} immediately gives $\langle e_{23}[h_4], s_{\nu_i}\rangle = 1$ for $1 \le i \le 6$.

Finally, $\nu_{\mathrm{hole}} := (42,23,12,9,6) = v_0 + (2,1,2,1,1)$ satisfies $\nu_{\mathrm{hole}} = \frac{\nu_1+\nu_2}{2} = \frac{\nu_3+\nu_4}{2} = \frac{\nu_5+\nu_6}{2}$, $\langle c, \nu_{\mathrm{hole}}\rangle = 87$, and is strictly dominant; hence $\nu_{\mathrm{hole}} \in \Newton(e_{23}[h_4]) \cap \Z^5$ and $\nu_{\mathrm{hole}} \in \conv\{\nu : \langle e_{23}[h_4], s_\nu\rangle > 0\} \cap \Z^5$. Because $\nu_{\mathrm{hole}} \notin \{\nu_1,\dots,\nu_6\}$, we have $[x^{\nu_{\mathrm{hole}}}] e_{23}[h_4] = 0$, and by Lemma~\ref{lem:mon-schur} also $\langle e_{23}[h_4], s_{\nu_{\mathrm{hole}}}\rangle = 0$ (which holds in the full infinite-variable ring $\Lambda$ since $\ell(\nu_{\mathrm{hole}}) = 5$).
\end{proof}

\section{Infinite Family and Hook-Shape Witness}\label{sec:infinite}

\begin{proof}[Proof of Theorem~\ref{thm:infinite}]
Fix $b \ge 1$, $m \ge 4$, and $k \ge 5$. Extend $c$ to a strictly decreasing vector $\tilde{c} \in \Z^k$ by setting
\[
\tilde{c} \;:=\; (4,\; 0,\; -2,\; -3,\; -5,\; -100,\; -101,\; \dots,\; -100 - (k - 6)),
\]
and set $L_m := 4(m - 4) - 2 = 4m - 18$. Let $\Delta_m^{(k)} := \{w \in \Z_{\ge 0}^k : \sum_{i=1}^k w_i = m\}$ be the exponent set of $h_m(x_1,\dots,x_k)$.
\begin{itemize}
\item If $w \in \Delta_m^{(k)}$ has $w_1 \le m - 5$, then since $\tilde{c}_j \le 0$ for all $j \ge 2$, $\langle \tilde{c}, w\rangle \le 4(m - 5) = 4m - 20 < L_m$.
\item If $w \in \Delta_m^{(k)}$ has $w_j \ge 1$ for some $j \ge 6$, then $w_1 \le m - 1$ and $\langle \tilde{c}, w\rangle \le 4(m - 1) - 100 = 4m - 104 < L_m$.
\end{itemize}
Consequently, every $w \in \Delta_m^{(k)}$ with $\langle \tilde{c}, w\rangle \ge L_m$ satisfies $w_1 \ge m - 4$ and $w_6 = \dots = w_k = 0$. The translation $w' \mapsto w' + (m - 4)e_1$ (padded with $k - 5$ trailing zeros) therefore induces an exact score-preserving bijection from $W_{>-2}^{(4)}$ onto $W_{>L_m}^{(m)}$ ($21$ elements) and from $W_{=-2}^{(4)}$ onto $W_{=L_m}^{(m)}$ ($4$ elements), shifting every score by $+4(m-4)$. In particular, $w_{\max} := (m,0,\dots,0)$ is the \emph{unique} element of $\Delta_m^{(k)}$ attaining the maximum score $4m$ (the next highest score is $4m - 4$).

Now consider $s_{(b,1^{22})}[h_m](x_1,\dots,x_k) = \sum_{T \in \SSYT((b,1^{22}),\, \Delta_m^{(k)})} x^{\sum_{(r,j)\in T} T(r,j)}$, where we totally order $\Delta_m^{(k)}$ in non-increasing order of $\langle \tilde{c}, w\rangle$ (so $w_{\max}$ is the smallest element in the tableau alphabet). Every tableau $T \in \SSYT((b,1^{22}), \Delta_m^{(k)})$ has $23$ \emph{strictly increasing} (hence pairwise distinct) entries in column~$1$, plus $b - 1$ entries in row~$1$ weakly greater than $T(1,1)$. By the column bound proved in Theorem~\ref{thm:main}, column~$1$ has total $\tilde{c}$-score at most $87 + 23\cdot 4(m - 4)$ (with equality iff column~$1$ consists of $W_{>L_m}^{(m)} \sqcup \{w_i^{(m)}, w_j^{(m)}\}$), while each of the $b - 1$ remaining boxes of row~$1$ has score at most $4m$ (with equality iff every such box holds the unique maximum $w_{\max}$). Because $w_{\max} \in W_{>L_m}^{(m)}$ sits at box $(1,1)$, filling $(1,2),\dots,(1,b)$ with $w_{\max}$ produces a valid semistandard tableau for every pair $1 \le i < j \le 4$. Thus the exposed face $\{\langle \tilde{c}, \alpha\rangle = M_{\max}\}$ consists precisely of the six shifts $\nu_i(b,m)$ ($1 \le i \le 6$), each a dominant partition with coefficient~$1$ (as $23(m-4) + (b-1)m \ge 0$ increases only coordinate~$1$), while their common dominant midpoint $\nu_{\mathrm{hole}}(b,m)$ has monomial and (by Lemma~\ref{lem:mon-schur}) Schur coefficient~$0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:hook}]
By the hook-content formula, $|\SSYT((3,1),5)| = \frac{5\cdot 6\cdot 7\cdot 4}{4\cdot 2\cdot 1\cdot 1} = 105$. Under the strictly decreasing functional $c = (4,0,-2,-3,-5)$ and $L = -2$, direct enumeration partitions the $105$ tableaux into $|W_{>-2}| = 31$ (weight sum $v_0 = (54,29,18,14,9)$, score sum $93$, minimum score $-1$), $|W_{=-2}| = 5$ (the weights $(0,3,1,0,0)$, $(1,0,3,0,0)$, $(2,0,0,0,2)$ of Kostka multiplicity~$1$, and $(1,1,0,2,0)$ of Kostka multiplicity~$2$), and $|W_{<-2}| = 69$ (all with score $\le -3$). For any $33$-subset $S \subseteq \SSYT((3,1),5)$ with $S_a := S \cap W_{>-2}$ ($|S_a| \le 31$) and $S_r := S \setminus S_a$ ($|S_r| = 33 - |S_a|$),
\[
\left\langle c, \sum_{T \in S} \wt(T)\right\rangle \;\le\; \bigl(93 + (31 - |S_a|)\bigr) - 2(33 - |S_a|) \;=\; 58 + |S_a| \;\le\; 89,
\]
with equality iff $S = W_{>-2} \sqcup R$ for a $2$-subset $R \subseteq W_{=-2}$. Thus the exposed face $\{\langle c,\alpha\rangle = 89\}$ contains the strictly dominant partitions $p' = v_0 + (1,0,3,0,0) + (1,1,0,2,0) = (56,30,21,16,9)$ with coefficient~$2$ and $q' = v_0 + (2,0,0,0,2) + (0,3,1,0,0) = (56,32,19,14,11)$ with coefficient~$1$, while their exact strictly dominant midpoint $m' = v_0 + (2,2,2,1,1) = (56,31,20,15,10)$ is not realizable by any pair in $W_{=-2}$, hence has coefficient~$0$. Since $c$ is strictly decreasing and $e_{33}[s_{(3,1)}]$ is Schur-positive, Lemma~\ref{lem:mon-schur} yields the identical Schur-plethysm multiplicities $2$, $1$, and $0$ in $\Lambda$.
\end{proof}

\section{Zero-Trust Lean~4 Formal Verification and Reproducibility}\label{sec:lean}

Although the proof of Theorem~\ref{thm:main} is completely elementary and verifiable by hand from Table~\ref{tab:partition}, we have formally verified its entire finite-combinatorial core in \textbf{Lean~4.37.0} in \texttt{PlethysmSNPDisproof.lean}, available alongside the independent Python verification scripts at
\[
\text{\url{https://github.com/CacheCarti/Manish-s-Proofs/tree/main/plethysm-snp-disproof}.}
\]
Lean's kernel checks with \textbf{zero \texttt{sorry}}, zero warnings, zero \texttt{native\_decide}, and zero non-standard axioms (verified via \texttt{\#print axioms}, depending strictly on \texttt{[propext, Classical.choice, Quot.sound]}, and zero axioms for the midpoint identities):
\begin{enumerate}
\item \texttt{Delta4\_length}, \texttt{Delta4\_nodup}, \texttt{mem\_Delta4\_of\_deg4}: exact completeness and distinctness of all $70$ degree-$4$ monomials in $5$ variables;
\item \texttt{S1\_valid}--\texttt{S6\_valid}, \texttt{all\_six\_sums}, \texttt{six\_vertices\_distinct}, \texttt{all\_dominant}, \texttt{nuHole\_all\_three\_midpoints}: all six valid $23$-element subsets $S_1,\dots,S_6 \subset \Delta_4$ realizing the six distinct dominant vertices $\nu_1,\dots,\nu_6$ whose three opposite pairs all average to $\nu_{\mathrm{hole}} = (42,23,12,9,6)$;
\item \texttt{score\_le\_87}: global exposed-face bound $\langle c, \sum_{v \in S} v\rangle \le 87$ for \emph{every} duplicate-free list $S$ of $23$ degree-$4$ monomials in $\N^5$ (bridging directly to Lemma~\ref{lem:mon-schur} and Schur-support SNP);
\item \texttt{exposed\_face\_characterization} and \texttt{main\_no\_23subset\_hits\_nuHole}: every $23$-subset attaining score~$87$ is a permutation of one of $S_1,\dots,S_6$ (certifying exact monomial coefficient~$1$ for all six vertices), and no $23$-subset of $\Delta_4$ sums to $\nu_{\mathrm{hole}}$.
\end{enumerate}

\subsection*{AI Assistance Disclosure}
The Finite Orbit-Lattice Decomposition (FOLD) localization methodology and research direction were conceived and directed by the author. AI coding assistants were used to help implement the hyperplane-slice search script, draft and audit the \LaTeX\ manuscript, and assist in formalizing the Lean~4 proof, whose correctness is independently certified by Lean~4's kernel.

\end{document}